\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,microtype,xcolor}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\Ch}{\widehat{\mathbb C}}
\newcommand{\M}{\mathcal M}
\newcommand{\Sc}{\mathcal S}
\newcommand{\T}{\mathbb T}

\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\artanh}{artanh}

\newcommand{\PaperTitle}{The Avkhadiev--Wirths (2006)\\ generalized Goodman conjecture is true}
\newcommand{\Further}[1]{(expanded version~\cite[#1]{companion})}
\title{\PaperTitle}
\author{Dave Goel}
\date{\small $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.24570831}{November 26, 2026, 21:48 UTC}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/CHTKA.KDNFE}{mathpreprints.org/CHTKA.KDNFE}}
\begin{document}
\maketitle
\thispagestyle{empty}
\interfootnotelinepenalty=10000
\skip\footins=7pt plus 6pt minus 3pt
\enlargethispage{28pt}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-26, 21:48 UTC} --- v2.70: \href{https://doi.org/10.5281/zenodo.24570831}{doi:10.5281/zenodo.24570831} (latest \href{https://doi.org/10.5281/zenodo.24570830}{24570830}) $\cdot$ \href{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v2.70}{GitHub v2.70}
\item \textbf{2026-11-27, 00:58 UTC} --- v2.80: \href{https://doi.org/10.5281/zenodo.24574005}{doi:10.5281/zenodo.24574005} $\cdot$ \href{https://hexagonmath.org/2611.01147}{Hexagon 2611.01147}
\item \textbf{2026-12-20, 21:07 UTC} --- v2.81: \href{https://doi.org/10.5281/zenodo.25463005}{doi:10.5281/zenodo.25463005} $\cdot$ \href{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v2.81}{GitHub v2.81}
\item \textbf{2026-12-22, 14:48 UTC} --- v3: \href{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v3}{GitHub v3}
\item \textbf{2026-12-22, 15:00 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25531479}{doi:10.5281/zenodo.25531479} $\cdot$ \href{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v4}{GitHub v4}
\end{itemize}
Expanded version, with further results~\cite{companion}: \url{https://doi.org/10.5281/zenodo.24570827}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v2.71/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-11-29-000143} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000143&version=1} registers 8 selected statements, for Theorems 1 and 3 only, on tag \url{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v2.71/lean} ). 187 of 214 checked statements are proved unconditionally (including Lemmas~4 and~5 and the sharpness in Theorem~3), and 27 (including Theorem~1, Theorem~2, the bounds in Theorem~3, Lemma~6, Proposition~7, and Lemma~8) are proved from five cited results (Robertson's inequality from de Branges (1985), the equality case of Bieberbach's second-coefficient bound from Bieberbach (1916) and Beliaev (2019, Theorem~3.3), the Marx--Strohh\"acker theorem from Marx (1933) and Strohh\"acker (1933), the planar Riemann mapping theorem from Rudin (1987, Theorem~14.8), and, for one statement in the outline of the proof, the coefficient bound of de Branges (1985)) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Of these 27 statements, one takes the coefficient bounds in Lemma~8 as its input.}
\setcounter{footnote}{2}
\begin{abstract}
Let $f$ be meromorphic and one-to-one in the unit disk, with a simple pole
at a point $p\in(0,1)$, $f(0)=0$ and $f'(0)=1$. Its Taylor coefficients
$a_n$ at the origin satisfy the sharp bound
$|a_n|\le A_n(p)=(1-p^{2n})/\bigl((1-p^2)p^{n-1}\bigr)$. Goodman conjectured this
bound, and Jenkins showed that it follows from the Bieberbach conjecture, now de
Branges' theorem. Let $h$
be a holomorphic self-map of the disk with $h(0)=0$. Then $f\circ h$ may have
poles, but it is holomorphic near $0$. In 2006 Avkhadiev and Wirths
conjectured that its Taylor coefficients satisfy the same bound. Their 2009 book named this the
generalized Goodman conjecture. It is the meromorphic counterpart of
Rogosinski's generalized Bieberbach conjecture, which de Branges' work
settled. It was known for $n\le2$,
for $n=3$ with $p<0.7$, for $n\ge4$ with $p<1/(2n-2)$, and for some classes
of $f$. We prove it for every $n$ and every $p$. The proof combines
three tools: Rogosinski's reduction, by which the $n$th Taylor coefficient of $f\circ h$
equals the $n$th coefficient of $Ef$, for a holomorphic $E$ with $|E|\le1$ that
depends on $n$; Jenkins' conformal map of the disk slit along $[p,1)$ onto the disk, a map
that fixes $0$ and has positive coefficients of $z,z^2,z^3,\dots$; and
Robertson's inequality for odd univalent functions.
For $n\ge2$, equality holds
only when $f(z)=z/\bigl((1-pz)(1-z/p)\bigr)$ and $h$ is a rotation. As a
consequence, we prove two conjectures of Avkhadiev and Wirths (2008): sharp bounds for the
derivatives of a meromorphic map from the disk, or from a convex
domain, into a simply connected domain of the sphere.\footnotemark[2]
\end{abstract}
\par

\section{Introduction}\label{sec:intro}

Let $\D=\{z:|z|<1\}$ and let $\Sc$ be the class of functions $F$ that are
holomorphic and one-to-one in $\D$ with $F(0)=0$ and $F'(0)=1$. Here and
below $[w^n]g$ denotes the coefficient of $w^n$ in the Taylor expansion of
$g$ at the origin. De Branges proved in 1985 that every $F\in\Sc$ satisfies
$|[w^n]F|\le n$~\cite{dB}.

Fix $p\in(0,1)$. We write $\M(p)$ for the class of functions $f$ that are
meromorphic and one-to-one in $\D$, have a simple pole at $p$ and no other
pole, and satisfy $f(0)=0$, $f'(0)=1$. Such an $f$ is holomorphic in the disk
$|z|<p$, so it has a Taylor expansion $f(z)=z+\sum_{n\ge2}a_nz^n$ there. The
sharp bound for these coefficients is
\begin{equation}\label{eq:An}
|a_n|\le A_n(p):=\frac{1-p^{2n}}{(1-p^2)\,p^{n-1}}
=p^{1-n}\sum_{j=0}^{n-1}p^{2j}\qquad(n\ge1),
\end{equation}
with equality for $n\ge2$ only for
\begin{equation}\label{eq:fp}
f_p(z)=\frac{z}{(1-pz)(1-z/p)} .
\end{equation}
Expanding~\eqref{eq:fp} as a product of two geometric series shows
$[z^n]f_p=A_n(p)$. Goodman proved~\eqref{eq:An} when all the coefficients of $f$ are
real, and conjectured it for all $f\in\M(p)$~\cite[Theorem~7 and p.~104]{Goo}.
Jenkins showed that it follows from the Bieberbach
conjecture~\cite[pp.~25--27]{Jen}; see also~\cite[Section~2.3]{AW09}.
By de Branges' theorem, \eqref{eq:An} holds. Its equality statement also holds:
Jenkins derived it from the equality case of the Bieberbach
conjecture~\cite[p.~26]{Jen}, which de Branges proved~\cite[p.~151]{dB}. Theorem~\ref{thm:main}
below, in its simplest case ($h(z)=z$ and no weight), proves this equality statement again; besides de Branges'
theorem it uses only Bieberbach's equality case for the second coefficient.

\paragraph{The conjecture.}
Let $h$ be holomorphic in $\D$ with $|h|<1$ and $h(0)=0$; we call such $h$ a
\emph{Schwarz function}. For $f\in\M(p)$ the composition $f\circ h$ is again
meromorphic in $\D$. It has a pole at every point where $h$ takes the value
$p$, and in general it is not one-to-one. It is, however, holomorphic in the
disk $|z|<p$, because $|h(z)|\le|z|$ there by Schwarz's lemma. So $f\circ h$
has a Taylor expansion at the origin, and its coefficients are the subject
of the following conjecture.

\begin{conjecture}[Avkhadiev and Wirths~\cite{AW06,AW09,AW13}]\label{conj:main}
For every $p\in(0,1)$, every $f\in\M(p)$, every Schwarz function $h$ and
every $n\ge1$,
\[
\bigl|[z^n](f\circ h)\bigr|\le A_n(p).
\]
\end{conjecture}

Avkhadiev and Wirths stated it in 2006, in a geometric form, as
inequality~(5) of~\cite{AW06} (Theorem~\ref{thm:geom} below). In their 2009
monograph \emph{Schwarz--Pick Type Inequalities}~\cite[Section~8.3, pp.~131--138]{AW09},
they named it the generalized Goodman conjecture and devoted half of the
closing open-problems chapter to it, alongside the Krzy\.z and angle conjectures. Their 2013
paper restates it for coefficients as Conjecture~1 of~\cite{AW13}, writing
$h(z)=z\omega(z)$ with $|\omega|\le1$, and credits it to~\cite{AW06}. With $h(z)=z$
it is the inequality~\eqref{eq:An}. It is the meromorphic counterpart of
Rogosinski's generalized Bieberbach conjecture: if $F\in\Sc$ and $h$ is a
Schwarz function, then $|[z^n](F\circ h)|\le n$~\cite{Rog}. The two bounds
match, since $A_n(p)\to n$ as $p\to1$. De Branges' work also settles
Rogosinski's conjecture: it proves Robertson's inequality for odd univalent
functions~\cite[pp.~137--138]{dB}, which implies Rogosinski's conjecture
(see~\cite[p.~172]{Sza}, and Lemmas~\ref{lem:transfer}
and~\ref{lem:product} below).

\paragraph{Earlier results.}
Avkhadiev and Wirths proved the conjecture for $n=2$ and every $p$, for
$n=3$ and $p<0.7$, and for each $n\ge4$ and $p<1/(2n-2)$~\cite[Theorem~8.3]{AW09},
and for every $n$ and $p$ when the complement of $f(\D)$ is
convex~\cite[Theorem~1]{AW07b} (see also~\cite[Theorem~8.4]{AW09}). That
concave-domain case has been used to derive Bohr--Rogosinski inequalities
for meromorphic subordination (for instance~\cite[Lemma~4.1]{AA}).
In~\cite{AW13} they proved the conjecture for every $n$ when the complement of $f(\D)$
belongs to one of two classes of starlike sets, and noted that the case
of real coefficients was known~\cite[p.~143]{AW13}. Bhowmik and Parveen proved it for $n\ge3$ and $p\le1/3$ for a subclass of
$\M(p)$ defined by a differential inequality~\cite{BP}; by contrast, a
related $\lambda$-deformed coefficient conjecture ($\lambda<1$) for that
subclass was recently disproved for $n=3$ and large $p$~\cite{LPW}.
Figure~\ref{fig:before} compares these results with ours.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig/F1_before_after.pdf}
\caption{The bound $A_n(p)$ of Conjecture~\ref{conj:main} for all $f\in\M(p)$:
solid where a theorem states the bound, hatched elsewhere. Left: before this
paper ($n=1$ is Schwarz's lemma; $n=2$; $n=3$ with $p<0.7$; $n\ge4$ with
$p<1/(2n-2)$~\cite[Theorem~8.3]{AW09}). Right: after
(Theorem~\ref{thm:main}). Rows $n=1,\dots,10$ are drawn; the pattern
continues for all $n$. Results for special classes of $f$ (convex
complements~\cite{AW07b}; two starlike
classes, every $n$~\cite{AW13}; a subclass, $n\ge3$ and
$p\le1/3$~\cite{BP}) are not shown.}\label{fig:before}
\end{figure}

\paragraph{Results.}
We prove the conjecture in the following stronger form, which allows a
bounded weight.

\begin{theorem}\label{thm:main}
Let $p\in(0,1)$, $f\in\M(p)$, $h$ a Schwarz function, and $e$ holomorphic in
$\D$ with $|e|\le1$. Then for every $n\ge1$
\[
\bigl|[z^n]\,e(z)f(h(z))\bigr|\le A_n(p).
\]
With $e=1$ this is Conjecture~\ref{conj:main}. For $e=1$ and $n\ge2$,
equality holds if and only if $f=f_p$ and $h(z)=\lambda z$ with $|\lambda|=1$.
For $e=1$ and $n=1$, equality holds exactly when $h(z)=\lambda z$ with
$|\lambda|=1$.
\end{theorem}

In the language of Robertson~\cite{Rob70}, who considered holomorphic $f$,
Theorem~\ref{thm:main} bounds the coefficients of the functions $e\cdot(f\circ h)$
quasi-subordinate to $f$.

The original statement of 2006 is geometric. Let $\Pi\subset\Ch$ be a
simply connected domain of the Riemann sphere whose complement has at least
two points. For $w_0\in\Pi\cap\C$ let $R(w_0,\Pi)$ be the conformal radius of
$\Pi$ at $w_0$, that is, $|\phi'(0)|$ for any conformal map $\phi$ of $\D$
onto $\Pi$ with $\phi(0)=w_0$. Let $\delta_\Pi$ be the hyperbolic distance in $\Pi$,
normalized by curvature $-4$, so that $\delta_\D(0,r)=\artanh r$.

\begin{theorem}\label{thm:geom}
Let $\Pi$ be as above with $\infty\in\Pi$, and let $G:\D\to\Pi$ be
holomorphic, as a map into the sphere, with $w_0=G(0)\ne\infty$. Put
$p=\tanh\delta_\Pi(w_0,\infty)$, a number in $(0,1)$. Then for every $n\ge1$
\[
\frac{|G^{(n)}(0)|}{n!}\le R(w_0,\Pi)\,\frac{1-p^{2n}}{(1-p^2)\,p^{n-1}}=R(w_0,\Pi)\,A_n(p) .
\]
For $n\ge2$ equality holds if and only if $G$ maps $\D$ one-to-one onto
$\Pi$ and the complement of $\Pi$ is a line segment lying on a line
through $w_0$.
\end{theorem}

In 2008 Avkhadiev and Wirths extended these estimates to maps defined on
other domains, and proved them when the target is a concave domain, that
is, when $\Pi$ is the complement of a compact convex set~\cite{AW08}. For a
general simply connected target they stated two conjectures, one for maps
on the disk and one for maps on convex domains~\cite[Conjectures~1 and~2]{AW08}.
Theorem~\ref{thm:deriv} below, a consequence of Theorem~\ref{thm:main},
proves both.

Again let $\Pi\subset\Ch$ be a simply connected domain whose complement has at least
two points. For a simply connected domain $\Omega\ne\C$, a point $z_0\in\Omega$ and a meromorphic map
$G:\Omega\to\Pi$ with $w_0=G(z_0)$ finite, put $R_s=R(z_0,\Omega)$ and
$R_t=R(w_0,\Pi)$, the conformal radii of the source and of the target. Let $p=\tanh\delta_\Pi(w_0,\infty)$ if $\infty\in\Pi$, and
$p=1$ otherwise; we put $A_k(1)=k$, the limit of $A_k(p)$ as $p\to1$. For
$0\le r\le1$ define
\begin{equation}\label{eq:Dn}
D_n(p,r)=\sum_{k=1}^n\binom{n-1}{k-1}r^{n-k}A_k(p)
=\frac{(r+1/p)^{n-1}-p^2(r+p)^{n-1}}{1-p^2},
\end{equation}
where the second expression, for $0<p<1$, follows from
$A_k(p)=(p^{1-k}-p^{k+1})/(1-p^2)$ and the binomial theorem.

\begin{theorem}\label{thm:deriv}
Let $\Pi\subset\Ch$ be a simply connected domain whose complement has at least two points,
let $\Omega$, $z_0$, $G$, $R_s$, $R_t$ and $p$ be as just defined, and let
$n\ge2$.
\begin{enumerate}
\item[(a)] If $\Omega=\D$, then
$R_s^n|G^{(n)}(z_0)|/(n!\,R_t)\le D_n(p,|z_0|)$.
\item[(b)] If $\Omega\ne\C$ is convex, then
$R_s^n|G^{(n)}(z_0)|/(n!\,R_t)\le D_n(p,1)$.
\end{enumerate}
Both bounds are sharp for every $p$ and $n$. Maps that attain them
(Section~\ref{sec:deriv}) are built from $f_p$; for $p=1$,
$f_1(z)=z/(1-z)^2$ is the Koebe function.
\end{theorem}

For planar targets ($p=1$) both bounds were known: (a) is
\cite[Theorem~2]{AW03} and (b) is in~\cite{AW07}; for concave $\Pi$ both are
in~\cite{AW08}. Part~(a) is~\cite[Conjecture~1]{AW08} and part~(b)
is~\cite[Conjecture~2]{AW08}. The new content is the case where
$\infty\in\Pi$ and $\Pi$ is not concave. Part~(a) for $n=2$, for $n=3$ with $p<0.7$,
and for $n\ge4$ with $p<1/(2n-2)$ also follows from~\cite[Theorem~8.3]{AW09}
by the argument of Section~\ref{sec:deriv}.

\paragraph{The idea of the proof.}
Three steps reduce Theorem~\ref{thm:main} to classical facts. First, the
coefficient $[z^n]\,e\,(f\circ h)$ equals $[w^n]\,E f$ for a holomorphic $E$
with $|E|\le1$ (Lemma~\ref{lem:transfer}); for $e=1$ this is due to
Rogosinski~\cite{Rog}, see also Szapiel~\cite{Sza}. So the inner map disappears and only a bounded factor
remains. Second, there is a conformal map $q$ of the slit disk
$\D\setminus[p,1)$ onto $\D$, built from the Joukowski map and one affine
map. The coefficient of $z^n$ in $q$ is positive for every $n\ge1$
(Lemma~\ref{lem:slit}; Jenkins~\cite[p.~25]{Jen}). The function $(f\circ q^{-1})/R$, where
$R=R(0,\D\setminus[p,1))=4p/(1+p)^2$ is the conformal radius of $\D\setminus[p,1)$ at $0$, has no
pole and lies in $\Sc$. Third, for $F\in\Sc$ and $|E|\le1$ one has
$|[w^k]FE|\le k$, a consequence of Robertson's inequality
(Lemma~\ref{lem:product}). For $F=(f\circ q^{-1})/R$ and $\Phi=F\cdot(E\circ q^{-1})$ this gives
$|[w^k]\Phi|\le k$, and $Ef=R\,\Phi\circ q$ on $\D\setminus[p,1)$. Since every power $q^k$ has nonnegative
coefficients, summing these estimates bounds $|[z^n]\,e\,(f\circ h)|$ by the coefficient of $z^n$ in
$R\sum_kk\,q^k$,
and this series is exactly $f_p$ of~\eqref{eq:fp}.

For a general weight $e$ we prove the first step by duality. The third step is classical (Robertson, MacGregor). With $e=1$
and $h(z)=z$, the second and third steps are Jenkins' proof
of~\eqref{eq:An}~\cite[pp.~25--26]{Jen}, which assumed the Bieberbach conjecture
$|[w^k]F|\le k$, now de Branges' theorem. The point of the proof is
that the second and third steps tolerate a bounded factor $E$, and the first
step turns the composition with $h$ into exactly such a factor.

\section{Three lemmas}\label{sec:lemmas}

\begin{lemma}[transfer]\label{lem:transfer}
Let $h$ be a Schwarz function, $e$ holomorphic in $\D$ with $|e|\le1$, and
$n\ge0$. There is a holomorphic $E$ in $\D$ with $|E|\le1$ such that
\[
[z^n]\,e(z)\,g(h(z))=[w^n]\,E(w)g(w)
\]
for every function $g$ holomorphic near $0$. Moreover $E(0)=e(0)h'(0)^n$.
\end{lemma}

\begin{proof}
Write $g(w)=\sum_{j\ge0}g_jw^j$ near $0$. Since $h^j=O(z^j)$, only $j\le n$
contribute, and
$[z^n]\,e\,g(h)=\sum_{j=0}^ng_j\Lambda(w^j)$, where
$\Lambda(P)=[z^n]\,e(z)P(h(z))$ for polynomials $P$. We claim
$|\Lambda(P)|\le\|P\|_1$, the norm of $P$ in $L^1$ of the normalized arc
measure $\sigma$ on the unit circle $\T$. Let $U$ be the Poisson integral of
$|P|$ on $\T$. Since $|P|$ is subharmonic, $|P|\le U$ in $\D$, and $U\circ h$
is harmonic. By Cauchy's formula on the circle of radius $r<1$,
\[
r^n|\Lambda(P)|\le\int_\T|P(h(r\zeta))|\,d\sigma(\zeta)
\le\int_\T U(h(r\zeta))\,d\sigma(\zeta)=U(h(0))=U(0)=\|P\|_1 ,
\]
where the first step uses $|e|\le1$. Letting $r\to1$ proves the claim. By the Hahn--Banach theorem and the duality
of $L^1$ and $L^\infty$ there is $v\in L^\infty(\T)$, $\|v\|_\infty\le1$,
with $\Lambda(P)=\int_\T vP\,d\sigma$ for every polynomial $P$. As
$\Lambda(w^j)=0$ for $j>n$, the function $w^nv(w)$ has no Fourier
coefficients of negative index, so it is the boundary function of a
holomorphic $E$ with $|E|\le1$. For $0\le j\le n$ the coefficient of
$w^{n-j}$ in $E$ is $\int_\T w^nv\,\overline w^{\,n-j}\,d\sigma
=\int_\T v\,w^j\,d\sigma=\Lambda(w^j)$. Hence
$\sum_{j\le n}g_j\Lambda(w^j)=[w^n]\,Eg$, and
$E(0)=\Lambda(w^n)=e(0)h'(0)^n$.
\end{proof}

For $e=1$ there is an explicit $E$, which avoids the duality argument. If $n=0$, then $E=1$. For $n\ge1$, put
$c_j=[z^n]h^j$ and $Q(w)=\sum_{j=1}^nc_jw^{n-j}$. Then
$[z^n]\,g(h)=\sum_jg_jc_j=[w^n]\,Qg$, so $E=Q$ works once we know $|Q|\le1$. For $|t|=1$ the function $(1+th)/(1-th)$ has
positive real part and value $1$ at the origin, and its coefficient of
$z^n$ is $2\sum_jc_jt^j$; Carath\'eodory's inequality bounds it by $2$.
Taking $t=1/w$ with $|w|=1$ gives $|Q(w)|\le1$ on $\T$, hence in $\D$. This is
Rogosinski's argument~\cite[(1.1.3) and Lemma~2]{Rog}. Szapiel~\cite[p.~172, (5)]{Sza}
proves an equivalent bound by the subordination principle and Schwarz's lemma.

\begin{lemma}[Jenkins' slit map]\label{lem:slit}
Let $J(z)=z+1/z$, $B=J(p)=p+1/p$ and $R=4/(B+2)$. There is a conformal map
$q$ of $\D\setminus[p,1)$ onto $\D$ with $q(0)=0$ and
\begin{equation}\label{eq:slit}
J(q(z))+2=R\,\bigl(J(z)+2\bigr).
\end{equation}
The coefficient of $z^n$ in $q$ is positive for every $n\ge1$, and
\begin{equation}\label{eq:majorant}
R\sum_{k\ge1}k\,q(z)^k=f_p(z)\quad\text{near }0 .
\end{equation}
\end{lemma}

\begin{figure}[t]
\centering
\includegraphics[width=0.78\textwidth]{fig/F2_slit_map.pdf}
\caption{The slit map $q$ of Lemma~\ref{lem:slit} for $p=1/2$: circles and
radii of the slit disk (left) and their images (right). The two edges of
the slit (heavy, left) go to the heavy arc of the unit circle around $1$
(right). The coefficient of $z^n$ in $q$ is positive for every $n\ge1$, so the
estimates of Lemma~\ref{lem:product} are summed with nonnegative weights
(Proposition~\ref{prop:core}).}\label{fig:slit}
\end{figure}

\begin{proof}
The Joukowski map $J$ sends $\D$ one-to-one onto $\Ch\setminus[-2,2]$, with
$J(0)=\infty$. On the radius $[p,1)$ it decreases from $B$ to $2$, so it sends
$\D\setminus[p,1)$ onto $\Ch\setminus[-2,B]$. The affine map
$x\mapsto R(x+2)-2$ fixes $-2$ and $\infty$ and sends $B$ to $2$, so it maps
$\Ch\setminus[-2,B]$ onto $\Ch\setminus[-2,2]$. Composing with $J^{-1}$
gives $q$ (Figure~\ref{fig:slit}). It fixes $0$: $J$ sends $0$ to $\infty$,
the affine map fixes $\infty$, and $J^{-1}$ sends $\infty$ to $0$.
Comparing the poles at $0$ in~\eqref{eq:slit} gives $q'(0)=1/R$; so
$R=\chi'(0)$, where $\chi=q^{-1}$, is the conformal radius of
$\D\setminus[p,1)$ at $0$.

Since $J(z)+2=(1+z)^2/z$, identity~\eqref{eq:slit} reads
$z(1+q)^2=Rq(1+z)^2$. Put $c=1/R-1=(1-p)^2/(4p)>0$. Then
$q(1+z)^2-z(1+q)^2=c\,z(1+q)^2$, and the left side factors as
$(q-z)(1-zq)$. Hence, near $0$,
\[
q=z+c\,z\,\frac{(1+q)^2}{1-zq}=z+c\,z\,(1+q)^2\sum_{m\ge0}(zq)^m .
\]
Write $q=\sum_{j\ge1}q_jz^j$. Then $q_1=1+c$, and for $n\ge2$ the coefficient
$q_n$ is a polynomial with nonnegative coefficients in $c,q_1,\dots,q_{n-1}$
that contains the term $2c\,q_{n-1}$. By induction every $q_n$ is positive.

Finally $\sum_kkq^k=q/(1-q)^2=1/(J(q)-2)$, and by~\eqref{eq:slit}
$J(q)-2=R\,(J(z)-B)$, because $4/R=B+2$. So
$R\sum_kkq^k=1/(J(z)-B)=z/(1-Bz+z^2)=f_p(z)$.
\end{proof}

\begin{lemma}[product estimate]\label{lem:product}
Let $F\in\Sc$ and let $E$ be holomorphic in $\D$ with $|E|\le1$. Then
$|[w^k]\,FE|\le k$ for every $k\ge1$.
\end{lemma}

\begin{proof}
Since $F(w)/w$ has no zeros, $F(w)=wM(w)^2$ with $M$ holomorphic and
$M(0)=1$. The odd function $F_2(z)=zM(z^2)$ satisfies
$F_2(z)^2=F(z^2)$ and is one-to-one: if $F_2(z_1)=F_2(z_2)$ then
$z_1^2=z_2^2$, and $z_2=-z_1\ne0$ would give
$F_2(z_1)=-F_2(z_1)=0$, which is impossible, since $F_2$
vanishes only at $0$. Write
$M(w)=\sum_{j\ge0}b_jw^j$, so $b_j$ is the coefficient of $z^{2j+1}$ in
$F_2$. Robertson's inequality, proved by de Branges~\cite{dB}, states
$\sum_{j=0}^{k-1}|b_j|^2\le k$. Let $M_k=\sum_{j<k}b_jw^j$. Only these terms
of $M$ reach the coefficient of $w^{k-1}$, so
\[
[w^k]\,FE=[w^{k-1}]\,M^2E=[w^{k-1}]\,(M_kE)\,M_k .
\]
By the Cauchy--Schwarz inequality for coefficients this is at most
$\|M_kE\|_{H^2}\|M_k\|_{H^2}\le\|M_k\|_{H^2}^2=\sum_{j<k}|b_j|^2\le k$.
\end{proof}

With $E=1$ this is Robertson's observation that his inequality implies
Bieberbach's~\cite{Rob}; see~\cite[p.~138]{dB}. The form with a bounded
factor $E$ is in~\cite[p.~256]{Fri}, where it is credited to MacGregor~\cite{MacG}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proposition}\label{prop:core}
Let $f\in\M(p)$ and let $E$ be holomorphic in $\D$ with $|E|\le1$. Then for
every $n\ge1$
\[
\bigl|[z^n]\,E f\bigr|\le A_n(p)-R\,q_n\,\bigl(1-|E(0)|\bigr),
\]
where $R$ and $q_n=[z^n]q>0$ are as in Lemma~\ref{lem:slit}.
\end{proposition}

\begin{proof}
Let $\chi=q^{-1}$, which maps $\D$ conformally onto $\D\setminus[p,1)$, with
$\chi(0)=0$ and $\chi'(0)=R$. Since $f$ has its only pole at $p\notin\chi(\D)$,
the function $F=(f\circ\chi)/R$ is holomorphic and one-to-one in $\D$, with
$F(0)=0$ and $F'(0)=1$; so $F\in\Sc$. The function $\Phi=F\cdot(E\circ\chi)$
satisfies $|[w^k]\Phi|\le k$ by Lemma~\ref{lem:product}, and
$[w^1]\Phi=E(0)$. On $\D\setminus[p,1)$ we have $Ef=R\,\Phi\circ q$.
Here $f$, $E$ and $q$ are functions of $z$, while $F$ and $\Phi$ are
functions of $w=q(z)$. Writing $\Phi(w)=\sum_kd_kw^k$ and using
$q(z)^k=O(z^k)$,
\[
[z^n]\,Ef=R\sum_{k=1}^nd_k\,[z^n]q^k .
\]
All the numbers $[z^n]q^k$ are nonnegative by Lemma~\ref{lem:slit}. Hence
\[
\bigl|[z^n]\,Ef\bigr|\le R\Bigl(|E(0)|\,q_n+\sum_{k=2}^nk\,[z^n]q^k\Bigr)
=R\sum_{k=1}^nk\,[z^n]q^k-Rq_n\bigl(1-|E(0)|\bigr),
\]
and $R\sum_{k=1}^nk\,[z^n]q^k=[z^n]f_p=A_n(p)$ by~\eqref{eq:majorant}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:transfer} with $g=f$ gives $[z^n]\,e\,f(h)=[w^n]\,E(w)f(w)$
for some $|E|\le1$. This is the coefficient bounded in
Proposition~\ref{prop:core}, and that proposition gives the bound.

Now let $e=1$. Then $E(0)=h'(0)^n$, and by Proposition~\ref{prop:core}
equality forces $|h'(0)|=1$, so $h(z)=\lambda z$ with $|\lambda|=1$ by
Schwarz's lemma. Conversely, for such $h$, $[z^n]f(\lambda z)=\lambda^na_n$.
For $n=1$ this has modulus $1=A_1(p)$ for every $f$. For $n\ge2$ we must
decide when $|a_n|=A_n(p)$. Since $a_n=[z^n]f$, Proposition~\ref{prop:core}
applies with $E=1$; then $\Phi=F$, and
equality in the proof of Proposition~\ref{prop:core} requires
$|d_2|=|[w^2]F|=2$, because $[z^n]q^2>0$ for $n\ge2$. By the equality case of
Bieberbach's inequality for the second coefficient~\cite{Bie}, $F(w)=w/(1-\eta w)^2$
with $|\eta|=1$, so $d_k=k\eta^{k-1}$. Equality in the triangle inequality
requires $d_1$ and $d_2$ to have the same argument, so $\eta=1$, $F$ is the
Koebe function, and $f=R\,F\circ q=R\,q/(1-q)^2=f_p$ by~\eqref{eq:majorant}.
Conversely $f=f_p$ and $h(z)=\lambda z$ with $|\lambda|=1$ give equality, since
$|[z^n]f_p(\lambda z)|=A_n(p)$.
\end{proof}

\section{The geometric form}\label{sec:geom}

\begin{figure}[t]
\centering
\includegraphics[width=0.7\textwidth]{fig/F3_extremal.pdf}
\caption{The image $f_p(\D)$ of the extremal function, for $p=1/2$ (the
case of equality in Theorems~\ref{thm:main} and~\ref{thm:geom}): $f_p$ maps
$\D$ onto the sphere minus the heavy segment $[-2,-2/9]$, whose line passes
through $f_p(0)=0$. The curves are images of the circles $|z|=0.25$, $0.7$
and $0.85$.}\label{fig:extremal}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:geom}]
Let $\phi:\D\to\Pi$ be a conformal map with $\phi(0)=w_0$; after a rotation of
$\D$ the point $\phi^{-1}(\infty)$ lies in $(0,1)$. Conformal maps preserve
hyperbolic distance, so $\delta_\D(0,\phi^{-1}(\infty))=\delta_\Pi(w_0,\infty)
=\artanh p$, that is, $\phi^{-1}(\infty)=p$. Put $a=\phi'(0)$ and
$f=(\phi-w_0)/a$, so $f\in\M(p)$ and $|a|=R(w_0,\Pi)$. The map
$h=\phi^{-1}\circ G$ is a Schwarz function; at the poles of $G$ it is
holomorphic because $\phi^{-1}$ is holomorphic at $\infty$ in the spherical
coordinate. Near $0$ we have $G=w_0+a\,f\circ h$, so
$G^{(n)}(0)/n!=a\,[z^n](f\circ h)$, and Theorem~\ref{thm:main} gives the
bound.

Let $n\ge2$. By Theorem~\ref{thm:main}, equality holds exactly when $f=f_p$
and $h$ is a rotation, that is, when $G$ maps $\D$ conformally onto
$\Pi=w_0+a\,f_p(\D)$. Since $f_p=1/(J-B)$ and $J(\D)=\Ch\setminus[-2,2]$,
the complement of $f_p(\D)$ is the segment $[-1/(B-2),-1/(B+2)]$, whose
line, the real axis, passes through $0=f_p(0)$ (Figure~\ref{fig:extremal}). So the complement of $\Pi$ is a
segment on a line through $w_0$. Conversely, let the complement of $\Pi$ be a
segment on a line through $w_0\in\Pi$, with endpoints at distances
$0<\ell_1<\ell_2$ from $w_0$. Put
\[
p=\frac{\sqrt{\ell_2}-\sqrt{\ell_1}}{\sqrt{\ell_2}+\sqrt{\ell_1}},\qquad |a|=\frac{4\ell_1\ell_2}{\ell_2-\ell_1},
\]
and choose the argument of $a$ so that $a/|a|=(w_0-\xi)/\ell_1$, where
$\xi$ is the endpoint nearer to $w_0$; that is, $a$ points from
$\xi$ towards $w_0$. With $B=p+1/p$ one
checks $|a|/(B+2)=\ell_1$ and $|a|/(B-2)=\ell_2$, so $w_0+a f_p$ maps $\D$ onto $\Pi$. Since this map sends $p$ to $\infty$, this $p$
is $\tanh\delta_\Pi(w_0,\infty)$, and $|a|=R(w_0,\Pi)$.
Every conformal map of $\D$ onto $\Pi$ sending $0$ to $w_0$ is this map
composed with a rotation, and attains equality for every $n$.
\end{proof}

\section{The two conjectures of 2008: proof of Theorem~\ref{thm:deriv}}\label{sec:deriv}

The planar case $p=1$ uses the weighted form of Rogosinski's estimate,
$|[z^k]\,E\,(F\circ h)|\le k$ for $F\in\Sc$ and $|E|\le1$, which follows from
Lemmas~\ref{lem:transfer} and~\ref{lem:product}; for $0<p<1$ we use
Theorem~\ref{thm:main}. In both
cases we need the following consequence.

\begin{lemma}\label{lem:centered}
Let $\Omega$, $z_0$, $G$, $\Pi$, $R_s$, $R_t$ and $p$ be as in
Theorem~\ref{thm:deriv}, let $\phi:\D\to\Omega$ be conformal with
$\phi(0)=z_0$ and $\phi'(0)=R_s$, and let $H=(G\circ\phi-w_0)/R_t$. Then $|[z^k]\,EH|\le A_k(p)$ for every $k\ge1$
and every holomorphic $E$ with $|E|\le1$.
\end{lemma}

\begin{proof}
Let $\psi:\D\to\Pi$ be conformal with $\psi(0)=w_0$, rotated so that
$\psi^{-1}(\infty)=p$ when $\infty\in\Pi$. Then $\psi=w_0+a\,f$ with $|a|=R_t$
and $f\in\M(p)$, or $f\in\Sc$ if $\infty\notin\Pi$. The map
$h=\psi^{-1}\circ G\circ\phi$ is a Schwarz function and $H=(a/R_t)\,f\circ h$.
Theorem~\ref{thm:main}, or Lemmas~\ref{lem:transfer} and~\ref{lem:product}
when $p=1$, give the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deriv}(a)]
Take $\phi(z)=(z_0+z)/(1+\overline{z_0}z)$, so $R_s=1-|z_0|^2$ and
$\phi^{-1}(z_0+R_sx)=x/(1-\overline{z_0}x)$. Hence
$G(z_0+R_sx)=w_0+R_t\,H\bigl(x/(1-\overline{z_0}x)\bigr)$, and since
$[x^n](x/(1-\overline{z_0}x))^k=\binom{n-1}{k-1}\overline{z_0}^{\,n-k}$,
\[
\frac{R_s^nG^{(n)}(z_0)}{n!\,R_t}=\sum_{k=1}^n\binom{n-1}{k-1}\overline{z_0}^{\,n-k}\,[z^k]H .
\]
Lemma~\ref{lem:centered} with $E=1$ gives the bound $D_n(p,|z_0|)$. For
sharpness take $z_0=r\ge0$, $\Pi=f_p(\D)$ and $G=f_p\circ\phi^{-1}$; then
$R_t=1$, $H=f_p$, and every term is nonnegative, so equality holds. Rotations of $\D$ give
the other $z_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deriv}(b)]
Let $\phi$ be as in Lemma~\ref{lem:centered} and $s=(\phi-z_0)/R_s$, a
normalized convex map. Then $G(z_0+R_sx)=w_0+R_tH(s^{-1}(x))$, and the
Lagrange inversion formula gives
\[
\frac{R_s^nG^{(n)}(z_0)}{n!\,R_t}=[x^n]\,H(s^{-1}(x))
=\frac1n\,[z^{n-1}]\,H'(z)\Bigl(\frac{z}{s(z)}\Bigr)^n .
\]
By the Marx--Strohh\"acker theorem~\cite{Marx,Str}, $\Real(s(z)/z)>1/2$; inversion maps this half-plane into the disk
$|w-1|<1$, so by Schwarz's lemma $z/s(z)=1+zv(z)$ with $|v|\le1$. Expanding
$(1+zv)^n=\sum_j\binom nj z^jv^j$, the term with $v^n$ does not reach
$z^{n-1}$, and since $[z^{n-1}]\,H'z^jv^j=[z^{k-1}]\,H'v^j$ with $k=n-j\ge1$, the
others are $\binom nj[z^{k-1}]\,H'v^j$.

For holomorphic $E=\sum\varepsilon_iz^i$ with $|E|\le1$, let
$\widetilde E=\sum_{i<k}(1-i/k)\varepsilon_iz^i$ be its Fej\'er mean of order
$k$. It is $\widetilde E(z)=\int_\T E(z\overline\zeta)\,K_k(\zeta)\,d\sigma(\zeta)$ with the
Fej\'er kernel $K_k(\zeta)=\sum_{|i|<k}(1-|i|/k)\zeta^i\ge0$, which has
$\int_\T K_k\,d\sigma=1$; so $|\widetilde E|\le1$. We need $\widetilde E$ because
Lemma~\ref{lem:centered} bounds the coefficients of $EH$, while the Lagrange
inversion formula produces $H'$. Writing $H=\sum_m\eta_mz^m$ (so $\eta_0=0$), both
$[z^{k-1}]\,H'E$ and $k\,[z^k]\,H\widetilde E$ equal
$\sum_{m=1}^k m\,\eta_m\varepsilon_{k-m}$, so
$|[z^{k-1}]\,H'E|\le kA_k(p)$ by Lemma~\ref{lem:centered}. We apply this
with $E=v^j$ and $k=n-j$. Since $\frac1n\binom nj k=\binom{n-1}{k-1}$,
summing over $j$ gives the bound $D_n(p,1)$.

For sharpness take $z_0=0$ and $\phi(z)=z/(1+z)$, which maps $\D$ onto the
half-plane $\Real x<1/2$ with $R_s=1$, and $G=f_p\circ\phi^{-1}$. Then
$R_t=1$, $\phi^{-1}(x)=x/(1-x)$, and
$[x^n]f_p(x/(1-x))=\sum_k\binom{n-1}{k-1}A_k(p)=D_n(p,1)$.
\end{proof}

\section{Discussion}\label{sec:discussion}
Theorem~\ref{thm:main} settles the generalized Goodman conjecture for every $n$
and every $p$, in a stronger weighted form; Figure~\ref{fig:before} shows what
was known before. For $e=1$ and $n\ge2$ only $f=f_p$ with a rotation $h$ attains
the bound, and Theorem~\ref{thm:deriv} resolves both derivative conjectures of
2008.

Several natural questions lie just beyond these theorems. If the inner map $h$
has a zero of order at least $d$ at the origin and $n\ge d$, then
$|[z^n](f\circ h)|\le A_m(p)$ with $m=\lfloor n/d\rfloor$, and equality occurs
precisely when $m$ divides $n$, for example for $f_p$ and
$h(z)=z^{n/m}$~\Further{Theorem~12}; for $d=2$ and $n=5$ we determine the exact
maximum~\Further{Proposition~13}. Finding the sharp bound when $m$ does not
divide $n$ remains open, beginning with $d=2$ and $n=7$.

One can also ask how rigid the extremal maps are. For $n\ge2$, if
$|[z^n](f\circ h)|\ge A_n(p)-\varepsilon$, then $f$ lies within
$C\varepsilon^{1/2}$ of $f_p$ in the chordal metric on the disk $|z|\le r$ for
any $r<1$, where $C$ depends only on $n$, $p$ and $r$, and the exponent $1/2$ is
sharp~\Further{Theorems~16 and~17}. The optimal constants $C$ are not known.

Finally, for meromorphic maps from an arbitrary simply connected source domain
$\Omega$ whose complement has at least two points, the bound of
Theorem~\ref{thm:deriv}(a) persists with $|z_0|$ replaced by
$\tau(\Omega,z_0)=\sup_{w\in\D}|R_s/(\phi(w)-z_0)-1/w|$, where $\phi$ maps $\D$
conformally onto $\Omega$ with $\phi(0)=z_0$ and $\phi'(0)=R_s>0$; this quantity
equals $|z_0|$ for the disk and is at most $1$ when $\Omega$ is
convex~\Further{Theorem~19}. For $n\ge2$ we characterize the extremal maps when
the target contains $\infty$~\Further{Theorem~20 and Corollary~21}, whereas the
extremal maps for a general source domain and a planar target remain to be
identified.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\end{document}